\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.94in,centering]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Blind barrier spectroscopy and the cost of detecting hidden dissipation},pdfauthor={Mark Gladden - Astra 6.2 Ultra}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\KL}{D_{\mathrm{KL}}}

\newcommand{\e}{\mathrm{e}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Blind barrier spectroscopy and the cost of detecting hidden dissipation}
\author{Mark Gladden - Astra 6.2 Ultra\\[2pt]\small EQP.ai research laboratory}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup\centering
  {\LARGE\bfseries Blind barrier spectroscopy\\[1pt]
   and the cost of detecting hidden dissipation\par}
  \vspace{0.8em}{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \endgroup\vspace{0.2em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We ask what the stationary odds of two observed states reveal about a Markov network as a single field varies. The finite graph is simple and three-vertex-connected. The two directions of each edge share a barrier slope, slope differences from one reference edge are rationally independent, and distinct simple paths with the same endpoints have distinct gains. Within this class the exact odds on an open interval determine the graph and the ordered reporters up to relabeling, all barrier-slope differences, all jump probabilities and the entropy production per jump. A shortest reporter path rules out confusing the spanning trees with their complements. With full population data and known row tilts, the sharp generic rank threshold for certifying detailed balance from a flat response is the arboricity, counting the baseline. Exact identification need not be statistically feasible. Even on a known, rapidly mixing complete graph, two systems with the same slopes can have a baseline entropy gap above 0.12 per jump while their full population curves differ by at most an inverse-factorial bound on a fixed field interval. We give the resulting lower bound on independent stationary draws and a separate shielding bound for individually controlled barriers.
\end{abstract}

\section{Which kinetics do stationary odds determine?}
Take two sites on opposite sides of a wheel and observe only the fractions of time spent at those two sites, by sampling stationary occupations rather than jump events. One spanning tree connects the two sites through the hub, another along the rim. Reversing the root of a tree interchanges the forward and reverse rates along just that path. Varying all edge barriers together can in principle separate the weights of these two paths. The difficulty is that the observed quantity is a quotient: the observer is given neither rooted tree sum, nor even the wheel itself.

Let $G=(V,E)$ be a finite simple undirected graph, with $n$ vertices, $m$ edges and two distinct, distinguishable reporters $s,t$. In our inverse problem there are at least four vertices, and deletion of any two leaves the graph connected. Both directions of each edge $e=ij$ carry positive rates. With a scalar field $z$ the off-diagonal rates and measured odds are
\begin{equation}\label{eq:model}
 q_{ij}(z)=k_{ij}\exp[(b_e+d_i)z],\qquad
 F(z)=\pi_t(z)/\pi_s(z).
\end{equation}
Here $k_{ij}>0$ and $b_e,d_i\in\R$. The generator $Q$ has these off-diagonal entries, zero off the graph, and row sums zero. The unique stationary probability column satisfies $Q^T\pi=0$. The input is the function $F$ on a nonempty open interval of the known coordinate $z$. The $d_i$ are not required to be known. The rate law and the following two restrictions are structural assumptions on \emph{both} candidate models:
\begin{enumerate}
\item For one (hence every) edge $f$, the $m-1$ numbers $b_e-b_f$, $e\ne f$, are linearly independent over $\Q$.
\item For any ordered pair of distinct vertices, the gains
$K(P)=\prod_{ij\in P}k_{ij}/k_{ji}$ on distinct oriented simple paths between them differ.
\end{enumerate}
The slope exception is a countable union of hyperplanes. The gain exceptions are finitely many proper algebraic sets, since distinct paths with the same endpoints use different edge sets. Neither condition supplies a finite numerical separation margin.

\begin{theorem}[Blind determination]\label{th:inverse}
Within this class, equality of the odds functions implies an isomorphism of graphs that matches the two ordered reporters, all barrier differences $b_e-b_f$, the reporter tilt $d_s-d_t$, and the embedded jump matrices
\[
 p_{ij}(z)=q_{ij}(z)\big/\sum_{h\ne i}q_{ih}(z)\quad(i\ne j),\qquad p_{ii}(z)=0
\]
at every real $z$. In particular the odds determine cycle affinities and stationary entropy production per jump at every field. These are identifiability statements comparing candidate models, not a decoder for finitely precise data. They do not determine the absolute time scale or the hidden row clocks.
\end{theorem}

There is no adjacency or nonplanarity qualification. On a four-rim wheel the graph and its planar dual are isomorphic. An argument that recovers only the unweighted tree-exchange graph would leave open which of two complementary edge sets carries a given rooted coefficient. We will use one color class of trees to settle this point. Section~\ref{sec:exact} gives the reconstruction proof, and Section~\ref{sec:experiments} separates it from finite exact sampling and from experiments with independent controls. Section~\ref{sec:rank} treats flat response of the \emph{full} stationary law. Its confluent rank defect is used in Section~\ref{sec:clique} to hide a finite dissipative current on a rapidly mixing clique. A complementary spatial obstruction under stronger controls is given in Section~\ref{sec:strip}.

The tree representation and the path interpretation of stationary weights are established forward formulas \cite{cetiner}. Static responses to kinetic perturbations obey thermodynamic bounds \cite{owen} and topology-dependent constraints \cite{aslyamov}. For a single perturbed edge even the stationary populations are mutually linear \cite{bebon}. Arithmetic reconstruction of connectivity from an unlabeled spectrum has precedents in metric graphs \cite{gutkin}, and an unlabeled basis-exchange graph determines a connected, loopless and coloopless matroid up to isomorphism and duality \cite{pineda}. Our observation is a ratio of two unknown exponential sums, rather than either of these combinatorial inputs. There are distinct ways to infer thermodynamic information from observed transitions and waiting times \cite{vandermeer}, including constraints on hidden paths from visible transitions \cite{maier}. The sampling bounds here do not concern those observations. Calvert \cite{calvert} shows that dense disordered networks can have equilibrium-like occupations despite extensive entropy production, including under static energy response. Our dense comparison concerns adversarial pairs with the same heterogeneous \emph{barrier} slopes, agreement over a whole interval, and a specified entropy difference per jump.

\section{Recovering the weighted and rooted trees}\label{sec:exact}
For a tree $T$ oriented toward $r$, let $A_r(T)$ be the product of its $n-1$ directed baseline rates, and put
\begin{equation}\label{eq:droot}
 D_r(X)=\sum_{T} A_r(T) X^T,\qquad X^T=\prod_{e\in T}X_e .
\end{equation}
Every nonroot contributes exactly one row factor, so the Markov chain tree theorem gives
\begin{equation}\label{eq:odds}
 F(z)=\e^{\delta z}\frac{D_t((\e^{b_e z})_e)}{D_s((\e^{b_e z})_e)},\qquad \delta=d_s-d_t .
\end{equation}
For any tree the coefficient ratio is
\begin{equation}\label{eq:color}
 R(T)=A_t(T)/A_s(T)=K(P_T),
\end{equation}
where $P_T$ runs from $s$ to $t$. Indeed all off-path factors agree in the two rootings.

\subsection{A common lattice for competing models}
\begin{lemma}\label{lem:coprime}
The two polynomials in \eqref{eq:odds} are coprime in the Laurent polynomial ring on the edges over $\C$. After a common shift of the slopes to make them rationally independent, their images remain coprime in the group algebra of any finitely generated additive subgroup of $\R$ containing the shifted slopes.
\end{lemma}
\begin{proof}
A factorization of a multiaffine polynomial partitions its variables among the nonconstant factors because degrees add in each variable. Homogeneity forces both factors homogeneous by comparing their least and greatest total degrees. Thus in a nontrivial factorization into two factors every spanning tree would have the same number of edges in the first variable set. In a biconnected graph any two distinct edges lie on a common simple cycle (subdivide both edges and use two internally disjoint paths between the new vertices). For an edge $e$ in the first set and $f$ in the second, extend the cycle minus $f$ to a spanning tree, then exchange $e$ for $f$. This contradicts constancy. Each $D_r$ is therefore irreducible and has no common coordinate factor in its terms, since there are no bridges. There are two distinct simple reporter paths. Extend each to a tree. Equation~\eqref{eq:color} and gain separation rule out proportionality. In particular the two irreducibles are coprime before localization, and inverting the coordinates preserves their coprimality.

Replace $b_e$ by $b_e+c$ and $d_i$ by $d_i-c$, leaving the rates unchanged. For a nonzero rational relation with coefficient sum zero the original slope hypothesis already prevents its vanishing. For every other relation at most one $c$ is forbidden. Choose $c$ outside this countable set. The group generated by the shifted slopes is now a free lattice $\Lambda$ on the edges. A finitely generated ambient group $\Gamma\subset\R$ is likewise free. By the Smith normal form, after integral changes of bases the torus projection associated with $\Lambda\subset\Gamma$ consists of discarding free torus coordinates and a map $(y_i)\mapsto(y_i^{h_i})$ with positive integers $h_i$. The common zero set of the coprime Laurent polynomials has codimension at least two, or is empty. Adjoining free torus coordinates preserves codimension. A finite surjective power map preserves codimension of its inverse images (equivalently, it is locally a finite covering of complex tori). Thus the pullbacks have no common divisor. This does not assert irreducibility of either pullback.
\end{proof}

Compare two models in the group algebra $\C[\Gamma]$ for the group generated by both shifted slope lists and both $\delta$'s. Distinct real exponentials are linearly independent on every open interval, as seen by taking consecutive derivatives at an interior point and inverting a Vandermonde matrix. Positive denominators allow cross multiplication, giving an identity of Laurent polynomials. By Lemma~\ref{lem:coprime} each fraction is reduced there, since the tilt monomial is a unit. In this unique factorization domain the two numerator-denominator pairs differ by one common unit, a scalar times a monomial. In particular their denominator supports
\[
 S=\left\{\lambda_T=\sum_{e\in T}b_e:T\text{ spanning tree}\right\}
\]
agree up to translation and their coefficients up to common scale. Within each model trees have distinct exponents. The numerator support is $S+\delta$. A nonempty finite subset of $\R$ has no nonzero translation symmetry, so $\delta$ and the pairing of numerator with denominator coefficients are fixed. We thus compare the same numerically colored support, without identifying the two original edge lattices in advance.

\subsection{Lifting scalar coincidences}
For distinct $a,b\in S$, consider all unordered representations of $a+b$ by two members of $S$, repetitions allowed. A translation of $S$ does not change uniqueness.
\begin{lemma}\label{lem:exchange}
The representation is unique precisely when the trees of $a$ and $b$ differ by a single basis exchange. An identification of two translated supports consequently matches their incidence vectors by a single permutation of the edges, possibly followed by complementing every basis.
\end{lemma}
\begin{proof}
By slope independence, equality of pair sums is equality of the two sums of incidence vectors. For a single exchange the common coordinates must occur twice, and the two remaining edges can be split in just one unordered way. Otherwise choose $e\in T\setminus U$. On the path in $U$ joining its endpoints choose an edge $f$ crossing the cut $T-e$. Then $T-e+f$ and $U-f+e$ are trees with unchanged incidence sum. If $|T\setminus U|\ge2$ this pair is different even after reordering. A repeated tree cannot represent the sum of two distinct incidence vectors, as some coordinate is odd.

Write $V_0=\{x\in\Q^m:\sum x_e=0\}$. All directed roots $\mathbf e_i-\mathbf e_j$ occur as differences of incident tree bases, by the cycle argument in Lemma~\ref{lem:coprime}. They span $V_0$, and the functional $x\mapsto\sum b_i x_i$ is injective on this \emph{rational} space. Its image is the rational span of support differences. In both representations this image is the same, so $m-1$ agrees. Composing the two identifications with this rational space and choosing a matched base point gives an affine bijection between the affine rational hulls of the bases carrying each individual basis to its mate. There is no convex-hull argument on the real line.

The linear part bijects the sets of directed roots since the pair-sum rule matches all exchanges. The images of $\mathbf e_i-\mathbf e_m$ for $i<m$ are distinct roots, the difference of any two again a root. Two distinct directed roots with that property share their positive index or their negative index. Three or more such roots share one index of the same sign throughout: once two share, say, their positive index but have different negative indices, a third without that positive index would have to share both negative indices. The other indices are all distinct and exhaust the remaining $m-1$. Thus the linear part is an edge permutation times one common sign. Every edge is present in some bases and absent in others. Each image coordinate must range over $\{0,1\}$ on the bases, fixing the additive coordinate constant as zero for the positive sign or one for the negative sign.
\end{proof}

\subsection{A path color detects complementation}
\begin{lemma}\label{lem:color}
Every color class of \eqref{eq:color} has a nonempty intersection of tree edge sets, and at least one class has union equal to all of $E$.
\end{lemma}
\begin{proof}
Gain separation identifies the class of $P$ exactly with the trees containing that simple reporter path. Their intersection contains $P$, which is nonempty. Choose a shortest reporter path in \emph{number of edges}. It has no chord, so any edge outside it can be added to it without forming a cycle. Extend the resulting forest to a spanning tree. Edges on the path already occur in every such extension.
\end{proof}
A complementary correspondence would send the class with full union to a class with empty intersection. The coefficients matched in the common lattice give exactly the same colors on both sides. Lemma~\ref{lem:color} forbids this alternative, including on a self-dual graph. For adjacent reporters the single-edge path already does the job. Now Whitney's 2-isomorphism theorem \cite{whitney} says that a cycle-matroid isomorphism between simple 3-connected graphs is induced by a vertex isomorphism. The edge permutation takes bases to bases and hence is such a matroid isomorphism. We have the graph \emph{and} a coherent identification of every rooted coefficient. Here is the role of 3-connectivity in this step. The bases determine the minimal edge sets meeting every tree, namely the minimal disconnecting cuts. Among these, a vertex star is recognized by the property that any two remaining edges lie on a common cycle: deleting a star leaves the biconnected graph obtained by removing its vertex, together with the isolated vertex. Any other minimal cut leaves two connected sides, each containing an edge, and no remaining cycle meets both sides. A basis-preserving edge bijection therefore sends stars to stars and preserves their incidences. This does not assert the same conclusion in the presence of a separating vertex pair.

Figure~\ref{fig:wheel} shows the distinction on the self-dual wheel.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/wheel.pdf}
\caption{One observed path class on the four-rim wheel. The ordered reporters are opposite rim vertices. The nine trees in B all contain the two highlighted spokes through vertex 0; collectively they use every edge in A. Thus their common edge set is that path, but the common edge set of their complements is empty (C). The nine trees are enumerated, not sampled.}\label{fig:wheel}
\end{figure}

\subsection{Which vertex is the root?}
Test a vertex $i$ and two of its neighbors $j,h$. For a spanning tree $H$ of $G-i$, compare the coefficients for the attachments $ij$ and $ih$. With root $r\ne i$ their ratio is $k_{ij}/k_{ih}$ independently of $H$, since $i$ is a leaf pointing toward $H$. With $r=i$ the ratio instead is
\[
 \frac{k_{ji}}{k_{hi}}\,\frac{A_j(H)}{A_h(H)}.
\]
Here the last ratio is the gain of the $h$-to-$j$ path in $H$. There are at least two such simple paths in the biconnected graph $G-i$. Each extends to a tree there, and their gains differ. The unique failure of invariance locates the root, first for the denominator and then for the numerator. For each $i$ use whichever root is different from $i$ to obtain the entire outgoing row up to one factor. For an exchange $T-e+f$ the frequency change gives $b_f-b_e$. Since every edge pair occurs, normalization of $k_{ij}\e^{b_e z}$ within its row now recovers $p(z)$ at every field.

For clarity, put $\lambda_i=\sum_{j\ne i}q_{ij}$, $A=\sum_i\pi_i\lambda_i$ and $\nu_i=\pi_i\lambda_i/A$ at the field of interest. Stationarity gives $\nu^T p=\nu^T$. On a directed edge, the flux per jump is $\nu_i p_{ij}=\pi_i q_{ij}/A$, so in Boltzmann units entropy production per jump is
\begin{equation}\label{eq:entropy}
 \mathcal S(p)=\sum_{i}\sum_{j:\,ij\in E}
 \nu_i p_{ij}\log\frac{\nu_i p_{ij}}{\nu_j p_{ji}} .
\end{equation}
The sum over a directed cycle of $\log(q_{ij}/q_{ji})$ equals the same sum for $p$ because the row scales telescope. These observations finish Theorem~\ref{th:inverse}. The entropy in \eqref{eq:entropy} is that of the resolved bidirectional Markov edges. The normalization divides the stationary entropy production rate by the mean jump rate $A$. It does not recover heat or entropy production assigned to unresolved parallel channels.

Multiplying each baseline row by $c_i>0$ changes the stationary law in inverse proportion to $c_i$, followed by normalization. The odds remain the same if and only if $c_s=c_t$. Once $p(0)$ has been matched, row scales are the only remaining freedom in $k$ and $F(0)$ fixes the reporter scale ratio, even if zero was outside the observation interval by analytic continuation. Arbitrary hidden $d_i$ and a common reporter shift remain invisible in the odds. Multiplying all rates by a common constant changes entropy production per unit time by that constant. No additional stationary measurements can fix an absolute time scale.

\section{Exact settings, additional controls and failure cases}\label{sec:experiments}
If $m\le M$ is known, there is also a finite exact-data consequence. There are finitely many labeled graph and terminal choices up to a vertex cap $M+1$. On each choice, model~\eqref{eq:model} has at most $2m+m+n\le4M+1$ real parameters. Use log prefactors for the positive rates and pad the smaller parameter spaces with dummy coordinates. The response is analytic in the parameters and in $z$ throughout the real connected observation interval. Sontag's analytic response theorem \cite[Theorem~2]{sontag} applied on this finite disjoint union implies that almost every tuple of $8M+3$ settings distinguishes every pair of response functions that differ anywhere on the interval. Apply the theorem to the full parameter manifolds before restricting to the promised class. Here the padded parameter dimension is $4M+1$ and the connected input manifold is the interval of fields. The same generic tuple works for all candidate pairs with this cap. This is a bound on \emph{settings with exact real outputs}, not on bits, draws or arithmetic work.

There is a more direct experiment on the same 3-connected, gain-separated class when the $m$ edge multipliers $X_e$ are individually addressable. Hold the row factors at their baseline values, and regard the control channels, not their endpoints, as labeled. The ratio then is $D_t(X)/D_s(X)$. For $S_0\subset E$, take a line $X=a+yv$ with generic positive $a$ and $v$ positive on $S_0$, zero elsewhere. The degree of $D_s(a+yv)$ is $\max_T|T\cap S_0|$, the graphic rank of $S_0$, because its highest coefficients are positive. Generic lines do not introduce common factors: the simultaneous affine zeros of $D_s,D_t$ have codimension at least two. For each $y,v$, translation of $a$ to $a+yv$ preserves that codimension, so even after allowing one free $y$ the bad pairs $(a,v)$ have positive codimension. This argument is over $\C$ and therefore excludes complex as well as real common roots. Finitely many chosen supports allow one common generic baseline $a$. The empty support gives a constant. At any $2m+1$ distinct settings with positive coordinates, cross multiplication of two possible fractions of degrees at most $m$ gives a polynomial of degree at most $2m$ with too many zeros unless the fractions agree.

The measured reduced denominator degree thus supplies a rank oracle. In particular it identifies all bases by rank tests, and the associated 3-connected graph by Whitney. For $S_0=T$ a tree, only $T$ contributes to the top coefficient. Normalizing the denominator at $y=0$ to one, the two leading coefficients divided by $\prod_{e\in T}v_e$ are $A_r(T)/D_s(a)$ for $r=s,t$. After graph recognition, leaf-attachment ratios need only polynomially many selected trees: for each test vertex and fixed pair of neighbors choose trees extending two different paths between those neighbors in its deletion, then fix one deletion tree per vertex for its row. This stronger protocol is not a method for performing independent perturbations with the scalar field in \eqref{eq:model}.

Several failures clarify the assumptions. At detailed balance the gain between fixed endpoints is independent of the path. Then the tree ratio is constant apart from the row tilt, even if all barrier slopes differ. Equal barrier slopes likewise leave only the row tilt, irrespective of reversibility. A subgraph glued to the rest at a single vertex can support a dissipative cycle that the stationary odds of two outside reporters never see: in each rooted weight the tree factor on the attached subgraph, oriented toward that vertex, is common and cancels. Independent slopes on the two \emph{directions} of an edge destroy the shared tree support in \eqref{eq:odds}. Pooling several states into each reporter gives a different ratio. These examples give no basis for inferring the kinetic law from a successful fit.

\section{Full-population flatness and forest partitions}\label{sec:rank}
Here the observation is stronger and the class of rates wider: the graph may be any finite simple connected graph with at least one edge, and we do not impose path-gain separation. In particular the equilibrium null is admissible. Suppose $d=0$, or that the row slopes are known and compensated. In the latter case use the normalized vector with coordinates $\pi_i(z)\e^{d_i z}$, which is stationary for the row-untilted generator by the stationary equation. All objects in this section refer to that generator. Put $u=\pi(0)$ and fix an orientation, with incidence matrix $D$ having $+1$ at the tail and $-1$ at the head. The stationary baseline current on $e=(i,j)$ is $J_e=u_i k_{ij}-u_j k_{ji}$. For prescribed distinct $z_1=0,z_2,\ldots,z_h$, define
\begin{equation}\label{eq:M}
 M_h=\begin{bmatrix}
 D\diag(\e^{b_ez_1})\\[-1pt] \vdots\\ D\diag(\e^{b_ez_h})
 \end{bmatrix},\qquad
 L_h=\begin{bmatrix}
 D\\[-1pt] \vdots\\ D\diag(b_e^{h-1})
 \end{bmatrix},
\end{equation}
where the blocks in $L_h$ run over each power $0,\ldots,h-1$. The field-$z$ block applied to $J$ is $-Q(z)^T u$. Therefore all the measured distributions equal $u$ if and only if $M_hJ=0$. The chain at baseline satisfies detailed balance precisely when $J=0$.

\begin{theorem}[Flat-response diagnostic]\label{th:forest}
For fixed distinct settings, outside a proper real-analytic exceptional set of slopes, the columns of $M_h$ indexed by $S_0$ are independent exactly when $S_0$ partitions into $h$ forests, allowing empty parts. The same assertion holds generically for $L_h$. Thus the least number of settings counting baseline for full column rank is the arboricity $a(G)$. At or above that number, flat full-population data certify detailed balance for the generic slopes. Below it, for every slope list and every such choice of settings, a reversible and an irreversible system can give exactly the same populations at those settings. This assertion is in the wider class of this section, without the path-gain promise.
\end{theorem}
\begin{proof}
In a square minor expand the determinant by its row blocks. Each allocation of the selected columns to the $h$ blocks in the required sizes contributes a sign, a product of square incidence minors, and an exponential
\[
 \exp\!\left(\sum_{e\in S_0} b_e z_{j(e)}\right)
\]
when the selected columns are $S_0$. A nonzero coefficient requires incidence-independent columns in each block. These are exactly forests: cycle columns have a signed linear relation, while removing a leaf proves independence on a forest inductively.

Conversely, for a forest partition, take in each row block a row set giving a nonsingular square minor on its allotted forest. The corresponding coefficient in the expansion is nonzero. No two allocations have the same linear form in the independent variables $(b_e)$, since the settings differ. Distinct such exponentials are linearly independent as functions of $b$, by restricting to a generic line with distinct exponents. Thus this minor is not identically zero. Taking the finitely many needed minors proves the criterion simultaneously for all $S_0$ outside a measure-zero exceptional set. For $L_h$ allocations give distinct ordinary monomials in the $b_e$ by the distinct power labels, with the same incidence coefficients. This establishes the forest criterion without assuming that affine rational independence alone suffices for these particular minors.

The threshold follows by the definition of arboricity. If full column rank fails, choose $0\ne J^0\in\ker M_h$, any positive probability vector $u$, and on each oriented edge strictly positive symmetric flux $c_e$. Use baseline fluxes $c_e+\epsilon J^0_e/2$ and $c_e-\epsilon J^0_e/2$, dividing each by its tail probability to obtain the rates. For sufficiently small positive $\epsilon$ these are positive, $u$ is stationary at all chosen settings, and the current is $\epsilon J^0\ne0$. Setting $\epsilon=0$ gives identical data under detailed balance. For a deterministic adaptive protocol counting the baseline among fewer than $a(G)$ total settings, first follow its branch on which every law equals $u$. Apply the construction to just those settings to obtain the same transcript.
\end{proof}

Whiteley's generic frame representation \cite{whiteley} gives graphic matroid unions with free block coefficients. The computation above checks that one exponential field, or its derivatives, realizes the same independence criterion. In the density formula of Nash-Williams \cite{nash}, $a(G)$ is the maximum over subgraphs on $v\ge2$ vertices of $\lceil |E'|/(v-1)\rceil$. Thus $a(K_n)=\lceil n/2\rceil$ and a simple planar graph needs at most three settings. The dense subgraph matters: adjoining a path of three edges to $K_5$ gives total density $13/7<2$ but still needs three. A forest already enforces detailed balance without any readings. The one-setting rank statement there is not a physical measurement requirement.

For the confluent matrix, $L_hJ=0$ says that the stationarity residual $Q(z)^Tu$ is $O(z^h)$ at zero. Let $V_0=\{v:\one^T v=0\}$. Since $Q(z)\one=0$, the restriction $T_z=Q(z)^T|_{V_0}$ maps $V_0$ into itself. At zero the full kernel is spanned by $u$, which has mass one, so $T_0$ is invertible. By continuity both $T_z$ and its inverse are bounded near zero. The identity $T_z(\pi(z)-u)=-Q(z)^Tu$ now gives the equivalence $L_hJ=0\iff\pi(z)=u+O(z^h)$.

\paragraph{A calibrated error bound.}
If $M_h$ has full column rank with smallest singular value $s_*>0$, then
\[
 \norm{J}_2^2\le s_*^{-2}\sum_{j=1}^h
 \norm{Q(z_j)}_2^2\norm{\pi(z_j)-u}_2^2 .
\]
Indeed each block residual equals $Q(z_j)^T(\pi(z_j)-u)$. For known lower bounds $f_*>0$ on every directed baseline flux and $A_*>0$ on total baseline activity, adding the two directed terms of \eqref{eq:entropy} on each edge gives
\[
 \mathcal S(p(0))=
 \frac1A\sum_{e=ij}J_e\log\frac{u_i k_{ij}}{u_j k_{ji}}
 \le \frac{\norm{J}_2^2}{f_*A_*}.
\]
Here each unoriented edge is counted once and $|\log x-\log y|\le |x-y|/\min(x,y)$. Applying this certificate requires bounds on the operator norms (or the norms themselves) and the flux and activity floors. Arboricity alone gives no lower bound on $s_*$ and the test does not recover $J$ from nonflat data.

\section{Factorially close populations on a calibrated clique}\label{sec:clique}
We now keep the graph, row tilts and all slopes fixed and known, and give the observer all $n$ stationary coordinates. Entropy is the baseline quantity in \eqref{eq:entropy}.
\begin{theorem}\label{th:clique}
Let $n\ge8$, $m=\binom n2$, $h=\lfloor n/4\rfloor$. For almost every choice of $0<b_e<1$ on $K_n$, there are two nonequilibrium rate systems satisfying both promises of Theorem~\ref{th:inverse}, with those slopes and $d=0$, whose entropies per jump differ by more than $0.12$. The two systems have the same exit rate at each vertex at baseline, between $0.9$ and $1.1$. If $Z\ge0$ and
\[
 \eta_Z=\tfrac52\e^{2Z} Z^h/h!\le\tfrac12 ,
\]
their laws satisfy
\begin{equation}\label{eq:contrast}
 \max_{|z|\le Z}\max_i n|\pi_i^{(1)}(z)-\pi_i^{(1/4)}(z)|\le4\eta_Z .
\end{equation}
At every fixed $|z|\le Z$ both semigroups contract total variation at rate at least $0.4\e^{-Z}$, independently of $n$. The pair does not depend on $Z$.
\end{theorem}
\begin{proof}
Fix an orientation and take $U=\ker L_h$. Every incidence block has rank at most $n-1$, hence $r=\dim U\ge m-h(n-1)\ge m/2$. For generic slopes $U$ is not contained in any coordinate hyperplane. Indeed the column matroid of $L_h$ then has the forest-partition description of Theorem~\ref{th:forest}, which is invariant under every permutation of the vertices. If one column were in no dependence with a nonzero coefficient at that column, deleting it would lower rank. Edge transitivity would make that true of every column, contradicting $r>0$.

Consider a vertex of the $r$-dimensional polytope $U\cap[-1/2,1/2]^m$. At least $r$ coordinates have magnitude $1/2$ there, since fewer active coordinate constraints leave a nonzero feasible line direction. Shrink this point slightly toward zero, then perturb it arbitrarily little within $U$, avoiding the finite union of proper coordinate sections. We obtain
\begin{equation}\label{eq:bias}
 \begin{gathered}
 Da=0,\qquad D\diag(b_e^k)a=0\quad(1\le k<h),\\
 0<|a_e|\le\tfrac12,\qquad \#\{e:|a_e|\ge0.45\}\ge m/2 .
 \end{gathered}
\end{equation}
The first condition is the zeroth moment. We can also require affine rational independence of $b$ at the outset, another full-measure condition. In particular the generic choices persist in open boxes that allocate the slopes to separate intervals of lengths and gaps of order $1/m$ inside $(0,1)$. These gaps concern individual slopes only.

For each oriented edge $e=(i,j)$ choose a common $0.9<\tau_e<1.1$. Use the two values $g=1,1/4$ in
\begin{equation}\label{eq:rates}
 q^{(g)}_{ij}(z)=\frac{\e^{b_e z}}{n-1}(\tau_e+g a_e),\qquad
 q^{(g)}_{ji}(z)=\frac{\e^{b_e z}}{n-1}(\tau_e-g a_e).
\end{equation}
The uniform distribution is stationary at zero by $Da=0$, and the exit rate at vertex $i$ there is the mean of its incident $\tau_e$. For two different simple paths with the same endpoints, some edge is used by exactly one. Varying its $\tau_e$ alone changes the ratio of gains nontrivially since $a_e\ne0$. The finitely many gain equalities in either system therefore exclude a measure-zero set of $\tau$ in the open box. Choose outside it. This last choice does not change any constraints on $a$.

Writing $\mathcal S_g=\mathcal S(p^{(g)}(0))$, the current on an oriented edge is $2g a_e/[n(n-1)]$ and the activity is $2\sum_e\tau_e/[n(n-1)]$. Substitution in \eqref{eq:entropy} gives
\begin{equation}\label{eq:gap}
 \mathcal S_g=\frac{\sum_e g a_e\log[(\tau_e+g a_e)/(\tau_e-g a_e)]}
 {\sum_e\tau_e}.
\end{equation}
In particular both systems carry nonzero irreversible flux. With $x=|a_e|$, let $\ell(x)=\log[(\tau_e+x)/(\tau_e-x)]$. It increases and is at least $2x/\tau_e$ by integration of its derivative. The difference of the two numerator contributions is at least $(3/4)x\ell(x)\ge3x^2/(2\tau_e)$. Counting only the large coordinates in \eqref{eq:bias} yields
\[
 \mathcal S_1-\mathcal S_{1/4}\ge \frac{3(0.45)^2}{4(1.1)^2}>0.12.
\]

Write $w_i=\sum_{j\ne i}(q_{ji}-q_{ij})$. In this expression each signed bias in \eqref{eq:rates} is multiplied by $\exp(b_ez)$. All powers below $h$ vanish by \eqref{eq:bias}. The exponential Taylor remainder is at most $\e^Z Z^h/h!$ for $|z|\le Z$. Since each vertex has $n-1$ incident edges and $2g|a_e|\le1$, it follows that $\norm w_\infty\le\e^Z Z^h/h!$. This alone is a divergence bound, not yet a bound on the relative populations.

To pass to the law, set $v_i=n\pi_i$ and $q_*=0.4\e^{-Z}/(n-1)$, a common lower bound on off-diagonal rates. At a maximizer of $v$, stationarity gives
\[
 nq_*(v_i-1)\le\sum_{j\ne i}q_{ji}(v_i-v_j)=v_i w_i .
\]
At a minimizer the inequality reverses. With $\eta=\norm{w}_\infty/(nq_*)\le\eta_Z$, these inequalities give $(1+\eta)^{-1}\le v_i\le(1-\eta)^{-1}$ for $\eta<1$. In particular $|v_i-1|\le2\eta_Z$ if $\eta_Z\le1/2$, proving \eqref{eq:contrast} for the pair. Finally the generator contains a uniform reset at rate $nq_*$, with remaining nonnegative off-diagonal rates. Two copies may use the same first reset and evolve together thereafter. This gives contraction by $\exp(-nq_* t)$, proving the claimed rate.
\end{proof}

For each fixed $Z>0$, $h!\ge(h/\e)^h$ makes the right side of \eqref{eq:contrast} at most $\exp[-(n/4)\log n+O_Z(n)]$. Matching is through derivative order $h-1$ for every population by Section~\ref{sec:rank}. The mechanism is cancellation in the current, not degeneracy of individual slopes or slow mixing. The factorial estimate also gives exponential suppression for $Z=cn$ with a sufficiently small positive constant $c$, since $2c+\frac14\log(4\e c)<0$ for small $c$. The mixing constant is then no longer uniform. There is no converse claim at larger fields. In fact for distinct slopes an exactly constant uniform law on an interval would force the signed bias to vanish on each incident edge by independence of distinct exponentials.

\subsection{Stationary sampling cost}
Consider independent complete-state draws after equilibration at fields that may depend on previous draws but remain in $[-Z,Z]$. Let $\varepsilon=4\eta_Z$ with $\eta_Z\le1/2$. For laws $p,q$ of one draw in the two experiments, $q_i\ge 2/(3n)$ and $|p_i-q_i|\le\varepsilon/n$. Hence
\[
 \KL(p\Vert q)\le \sum_i(p_i-q_i)^2/q_i\le\tfrac32\varepsilon^2 .
\]
The first inequality follows from $\log x\le x-1$. Include any independent random seed in the transcript. Given that seed and the past observations, the next field is the same function of the history in both experiments. The KL chain rule thus bounds the divergence of $N$ draws and their settings by $3N\varepsilon^2/2$. A test succeeding with probability at least $1/2+\gamma$ under each hypothesis needs total variation at least $2\gamma$. Pinsker's inequality then gives $N\ge16\gamma^2/(3\varepsilon^2)$ when $\varepsilon>0$. An estimator uniformly within a fixed tolerance below half the entropy gap with this success probability would give a test by thresholding at the midpoint. For fixed $Z>0$ it therefore needs at least
\[
 \exp\!\left[\tfrac n2\log n-O_Z(n)\right]
\]
draws for constant advantage. For draws supplied conditional on membership in any chosen reporter pair $s,t$, the success parameter is $p_t/(p_s+p_t)$. Since each coordinate is between $2/(3n)$ and $2/n$, this parameter lies in $[1/4,3/4]$. Cross multiplication bounds its change between the models by $(\varepsilon/n)/(p_s+p_t)\le3\varepsilon/4$. Its Bernoulli KL is therefore at most $3\varepsilon^2$ per retained draw, giving the same sample order without observing the number discarded. At $Z=0$ the laws coincide exactly. These are independent stationary sampling experiments, not observations of jump directions, absences from a site, or time correlations.

Figure~\ref{fig:clique} contrasts the stationary signal with the entropy difference for the finite examples in Table~\ref{tab:clique}.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/clique.pdf}
\caption{Two measurements on the same six clique examples. A: at baseline, the more strongly driven member has higher entropy per jump. B: the matched-slope series gives the maximum of $n\max_i|\Delta\pi_i|$ over 81 fields in $[-1,1]$; the control reverses the slope assignment with biases fixed and measures only $z=1$. Lines connect discrete examples. The grid values are not interval bounds; only the $n=8,12$ moment witnesses are rationally certified.}\label{fig:clique}
\end{figure}

\subsection{A separate microscopic instability}
An argument for labeled microscopic ratios explains why proving an \emph{entropy} gap required a separate construction. Keep $K_n$, the reporter labels and slopes in $[0,1]$ affinely independent over $\Q$ fixed, with zero row slopes. Freeze one outgoing rate at one per vertex and vary the remaining $D=n(n-2)$ log rates in $[-a,a]$, for a fixed $a>0$. Throughout $z\in[-2,2]$ the directed rates lie between positive constants depending only on $a$. From
$\pi_i\sum_{j\ne i}q_{ij}=\sum_{j\ne i}\pi_jq_{ji}$ we obtain $c/n\le\pi_i\le C/n$. Thus the labeled odds are uniformly bounded.

For a complex field in the Bernstein ellipse around $[-1,1]$ with parameter $\rho=1+c_0/n$, its real part lies in $[-2,2]$ and $(n-1)|\Im z|<\pi/4$ if $c_0$ is small. The terms of the denominator tree sum have phases of magnitude at most $(n-1)|\Im z|$, whence $|D_s(\e^{bz})|\ge D_s(\e^{b\Re z})/\sqrt2$. The numerator modulus is at most its value at $\Re z$. The analytic continuation of the odds is therefore uniformly bounded on the ellipse. Composing with $z=(w+w^{-1})/2$ bounds the Chebyshev coefficients of order $k$ by $2C'\rho^{-k}$ by Cauchy's inequality. Summing the tail from $K$ costs at most $C''n\exp(-cK/n)$.

Map the boundary of the log-rate cube to its first $D-1$ real Chebyshev coefficients (indices $0$ through $D-2$). This is continuous, and the cube boundary is antipodally homeomorphic to $S^{D-1}$. Borsuk--Ulam supplies antipodal points with identical images. Their odds curves differ by at most $Cn\exp(-cn)$ on the full interval, yet one coordinate is $a$ versus $-a$. The corresponding outgoing ratio to its frozen row entry differs by a factor $\e^{2a}$. If gain separation is required, perturb the two configurations by arbitrarily small amounts at each finite $n$. Such perturbations exist even with one row rate pinned, since normalizing arbitrary rates by their pinned entries preserves all same-endpoint path-gain comparisons. Uniform continuity in $z$ on the compact interval preserves the contrast bound with a larger constant and a fixed multiplicative ratio gap. This argument concerns a ratio of two jump probabilities, not an order-one individual probability on a dense graph, and not an entropy gap.

\section{Shielding with independently addressable barriers}\label{sec:strip}
The preceding clique hides a current from one field even with all states visible. A layered graph presents a different obstruction when only the end reporters are visible, even if every edge can be set independently.

For $L\ge1$ use $2L+1$ triangle layers indexed $0,\ldots,2L$ and join like vertices of consecutive layers. After deleting any two vertices each layer remains nonempty and connected, and some matching edge survives across each cut. Both baseline systems have rate one in both directions on every edge except that, in the driven system, clockwise triangle rates are two in layers $L,\ldots,2L$. Observe the odds $F=\pi_{(0,1)}/\pi_{(0,0)}$. Uniform baseline occupations follow from zero vertex imbalance in either system. In the driven system, summing the unnormalized clockwise net currents times their log ratios gives $3(L+1)\log 2$, against total unnormalized activity $27L+9$. Here $27L+9$ counts all directed rates, including the matching edges. The common uniform factor cancels. The baseline entropy gap per jump is therefore $3(L+1)\log(2)/(27L+9)\to\log(2)/9$.

\begin{proposition}\label{prop:strip}
Independently multiply both rates on each edge by any $x_e\in[1,B]$. The reversible system has $F=1$, and the driven system satisfies
\begin{equation}\label{eq:strip}
 |F-1|\le C B^{3/2}\exp(-c L/\sqrt B)
\end{equation}
for absolute $C,c>0$. For the explicit pair, some choices with $B\asymp (L/\log L)^2$ attain inverse-polynomial contrast, and $B=L^2$ suffices for contrast bounded below by a positive constant as $L\to\infty$.
\end{proposition}
\begin{proof}
Normalize the driven stationary weights $u_{k,a}$ to have minimum one in layer $L$. For distinct sites $i,j$ there, stationarity gives $u_i q_{ij}\le\sum_{h\ne j}u_h q_{hj}=u_j\sum_{h\ne j}q_{jh}$. Thus their ratio is at most $8B$, using the minimum edge rate and the maximum total exit rate. Layers $0,\ldots,L-1$ are harmonic with symmetric conductances, reflecting left end and fixed data $u_L$. The maximum principle puts their weights in $[1,8B]$.

Let $H_k$ be the sum of $x_e(\Delta_e u)^2$ over triangle edges in layer $k<L$, and $A_k$ the analogous sum over the three matching edges from $k$ to $k+1$. Denote the (unweighted) mean of the three layer values by $\bar u_k$. Put $E_k=\sum_{j=0}^k H_j+\sum_{j=0}^{k-1} A_j$. Multiply the harmonic equations by the weight at their vertex and sum over the prefix through $k$. Internal edges give their squared differences. The only boundary is cut $k$, with zero total flux by the sum of the unweighted equations on that same prefix. With $x_{k,a}$ denoting a matching edge this gives
\begin{align*}
 E_k&=\sum_a (u_{k,a}-\bar u_k)x_{k,a}(u_{k+1,a}-u_{k,a})\\
 &\le (BH_k A_k/3)^{1/2}.
\end{align*}
Indeed the unweighted triangle energy is $3\sum_a(u_{k,a}-\bar u_k)^2$. For $1\le k\le L-2$,
\[
 E_{k+1}-E_{k-1}\ge H_k+A_k\ge2\sqrt{3/B}\,E_k .
\]
Since $E_k$ is nondecreasing, $E_{k+1}\ge(1+2\sqrt{3/B})E_{k-1}$. There are $\lfloor (L-1)/2\rfloor$ such two-step factors between $E_0$ and $E_{L-1}$. At the other end the harmonic extension minimizes its Dirichlet energy, including the matching edges to the data. This follows by expanding the energy around the extension against any difference vanishing at the data, where the cross term is the harmonic equation. Comparing to the free layers held at one yields $E_{L-1}\le3B(8B-1)^2$. Iterating from $E_0$, using $\log(1+2\sqrt{3/B})\ge c'/\sqrt B$ for $B\ge1$ and adjusting constants for end layers, proves \eqref{eq:strip} since $|F-1|\le\sqrt{H_0}$.

For the resolving experiment let $B\ge2$. Set passive triangle conductances to one and every matching edge before layer $L$ to $B$. Across subsequent cuts set them to one. In layer $L$ multiply the edge $01$ by $B$ and each other triangle edge by $B/2$, preserving its clockwise bias. In later triangles use multiplier $B$. Each cut now has a common matching multiplier, so zero total flux makes all layer sums equal. Renormalize that sum to one. For the transverse vector $w_k=u_k-\one/3$ the passive equations give
\[
 B(w_{k+1}-2w_k+w_{k-1})=3w_k,\qquad w_{-1}=w_0 .
\]
Solving this recurrence, with $\cosh\alpha=1+3/(2B)$, gives
\begin{equation}\label{eq:mode}
 w_k=\frac{\cosh((k+1/2)\alpha)}{\cosh((L+1/2)\alpha)}w_L
 \quad(0\le k\le L).
\end{equation}
In particular $B\norm{u_L-u_{L-1}}=O(\sqrt B)$ uniformly in $L$, since the ratio of the adjacent hyperbolic cosines is at least $\exp(-\alpha)$ and $w_L$ is bounded.

The triangle generator in layer $L$ divided by $B$ is
\[
 H=\begin{pmatrix}-5/2&2&1/2\\ 1&-2&1\\1&1/2&-3/2\end{pmatrix},
 \qquad H^T h_0=0,\quad h_0=(10,13,12)^T/35 .
\]
Its stationarity equation reads $BH^T u_L+B(u_{L-1}-u_L)+(u_{L+1}-u_L)=0$. Thus $H^T u_L=O(B^{-1/2})$, and invertibility on zero-sum vectors gives $u_L=h_0+O(B^{-1/2})$ uniformly in $L$. Write $g_L=\cosh(\alpha/2)/\cosh((L+1/2)\alpha)$. By \eqref{eq:mode}, $u_{0,1}-u_{0,0}=g_L(3/35+O(B^{-1/2}))$, while $u_{0,0}$ is a convex combination of $1/3$ and $u_{L,0}$ and hence bounded above and below as $B\to\infty$. This proves $|F-1|\asymp g_L$ in that range. Since $\alpha\sim\sqrt{3/B}$, the stated choices give respectively inverse-polynomial contrast and $g_L\to1/\cosh(\sqrt3)$.
\end{proof}

For $B=o((L/\log L)^2)$, \eqref{eq:strip} is smaller than every inverse polynomial. If only independent draws conditional on one of the two reporters are observed, their parameter $F/(1+F)$ is within $O(|F-1|)$ of $1/2$. The same KL argument as for the clique gives an inverse-square sample lower bound, including adaptive choices. Conversely, a sample mean from the designed setting distinguishes this \emph{known pair} with $O(|F-1|^{-2})$ draws by its variance bound. This locates the order of the resource for polynomial resolution of this pair, not the sharp onset of constant contrast. No counts of discarded observations, dwell times or other sites enter this protocol.

Figure~\ref{fig:strip} illustrates the geometry and compares the three settings on the explicit pair.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/strip.pdf}
\caption{Spatial shielding with independent controls. A: schematic of the five triangle layers at $L=2$; only filled or open circles denote vertices. The driven system has clockwise rate two rather than one in layers $L,\ldots,2L$ before perturbation. B: $|F-1|$ for the designed settings at $B=2$, $B=\max\{2,(L/\log L)^2\}$ (log schedule), and $B=L^2$. At $L=3$, the split square and diamond distinguish the log and quadratic settings (0.0541 and 0.0658). For $B=2$, values below $10^{-12}$ are omitted as unresolved. Lines join the finite evaluations, not asymptotic fits.}\label{fig:strip}
\end{figure}

Neither explicit strip satisfies the gain promise: the reversible member and the passive triangles of the driven member have repeated path gains. At fixed $L,B$, the odds are uniformly continuous in the rates over the compact multiplier box, and baseline entropy is continuous. Small gain-separating perturbations therefore preserve the entropy gap up to arbitrarily small loss and increase the contrast bound by at most any prescribed tolerance. On a bounded field interval with $B>1$, choose common affinely rationally independent slopes with spread small enough that $\exp[(\max b-\min b)|z|]\le B$. Use zero row tilts in both models. Dividing all multipliers by their minimum puts them in the box without changing the odds. There is no quantitative genericity margin; the resolving protocol needs separate controls on the explicit pair.

\section{Finite checks and limits of the experiments}
On the wheel with four rim vertices, take opposite rim reporters and assign a different prime to each oriented edge ratio, using its reciprocal in the reverse direction. Unique factorization separates distinct paths. Enumeration gives 45 trees in nine path classes. Every true class has at least two common edges, and three of the complemented classes have no common edge. In exact rank examples using settings $0,1,\ldots$ and slopes $\log p_e$ with suitable positive integers $p_e$, the successive ranks on $K_4$ are $3,6$ and on $K_5$ are $4,8,10$. With a three-edge tail on $K_5$ the ranks are $7,11,13$. These are algebraic examples, not a conditioning test.

Two independent small inverse checks use distinct measurement models. Over the prime field of order $1{,}000{,}003$, a degree cap of 120 and 243 scalar odds of a six-edge example recover a reduced numerator and denominator of degree 113 on 16 common frequencies. One can do this by solving the homogeneous linear interpolation equations and reducing to minimal degree. Matching the unique pair sums to single exchanges gives 48 correspondences on the trees of $K_4$. The adjacent reporter coefficient test rejects 24 dual correspondences, leaving 24 vertex permutations, each returning both reporters and the directed branching matrix modulo the prime. The edge cap already forces $K_4$ among simple 3-connected graphs. The integer slopes have no pair-sum collisions beyond those forced by the tree incidences, but they are not affinely rationally independent. In a separate differential check, with fixed graphs and integer slopes having no unintended pair-sum collisions, modular Jacobian ranks for the log rates, slopes and reporter tilt are $15,26,22$ on $K_4,K_5,K_{3,3}$, respectively, matching $3m-n+1$ after the row and slope gauges. Setting all slopes equal gives rank two at the tested parameter points. These differential checks are local and do not identify an unknown topology. Separately, in the addressable setting, an exact rational calculation on $K_4$ querying all 64 supports, 13 settings per support including repeats, checks all 12 directed jump probabilities and gives entropy per jump about $0.103706$. Rescaling the hidden clocks while keeping the reporter scales equal preserves the odds exactly.

Table~\ref{tab:clique} reports checks of the moment construction. Orient edges by increasing label. Assign slopes by permuting $1,\ldots,m$ and dividing by $m+1$. On $L_h a=0$, maximize a linear objective subject to $|a_e|\le1/2$. For $n=8,12$ the active cube faces allow rational reconstruction, verifying every moment equation and coordinate bound exactly. For the larger graphs the solves are floating point. The table uses $z=-1,-0.975,\ldots,1$ and compares a single $z=1$ control obtained by reversing the assignment of the slope list while keeping the biases fixed. The change after reversal tests the connection between slope and bias. The grid maxima are not interval certificates, and these rational slopes do not test genericity.
\par\medskip\noindent\begin{minipage}{\linewidth}\captionsetup{type=table}
\centering\small
\caption{Baseline entropy and stationary contrast in complete-graph examples. Contrasts are in units of $n\max_i|\Delta\pi_i|$.}\label{tab:clique}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $h$ & $\mathcal S_{1/4}$ & $\mathcal S_{1}$ & Grid maximum & Reversed, $z=1$\\
\midrule
8 &2&0.019748&0.343527&$7.969\times10^{-3}$&0.06290\\
12&3&0.019750&0.342879&$6.627\times10^{-4}$&0.1158\phantom{0}\\
16&4&0.020024&0.348495&$4.920\times10^{-5}$&0.05977\\
20&5&0.019902&0.344911&$2.893\times10^{-6}$&0.07955\\
24&6&0.020177&0.350429&$1.025\times10^{-7}$&0.05822\\
28&7&0.020005&0.347391&$2.042\times10^{-9}$&0.05964\\
\bottomrule
\end{tabular}
\end{minipage}\par\medskip

For comparison, at $L=16$ the strip's baseline gap is $0.08016$. Its designed contrast is $2.34\times10^{-9}$ at $B=2$, $0.00350$ at $B=(L/\log L)^2$, and $0.08594$ at $B=L^2$. Sparse double-precision solves at larger $L$ and fixed $B$ give signed values at the roundoff floor. Their apparent leveling should not be compared with an asymptotic decay exponent. Inverse resistor networks provide related examples where the geometry and placement of boundary measurements matter \cite{borcea}.

What remains open here is an inference guarantee at attainable accuracy for one bounded field and two reporters on a physically testable family. Separated individual slopes and fast mixing alone do not provide such a guarantee. The field law in \eqref{eq:model} would itself need independent experimental validation. Nothing in the exact inverse theorem provides a polynomial-time fit or certifies its generic promises from noisy data.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 Ultra and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}